\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage[margin=1.15in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{rgb}{0.1,0.1,0.55}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\qbin}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\musta}{\mu^{*}}

\begin{document}

\hypersetup{pdftitle={The irrationality exponents of theta values at the nome 1/b},pdfauthor={Shawn Krisman}}

\title[Irrationality exponents of theta values]{Cyclotomic content of Tschakaloff--Pad\'e approximants and the
irrationality exponents of $\theta_3(1/b)$, $\theta_4(1/b)$ and $\psi(1/x)$}

\author{Shawn Krisman}


\begin{abstract}
We prove that for every integer $b\ge2$ the irrationality exponents of $\theta_3(1/b)$, $\theta_4(1/b)$ and
$\sum_{n\ge0}b^{-n^2}$ are at most $(17+\sqrt{145})/12=2.42013\ldots$, and that the same bound holds for Ramanujan's
$\psi(1/x)=\sum_{n\ge0}x^{-n(n+1)/2}$ for every integer $x$ with $|x|\ge2$. The previous bound for all of these
numbers was $(3+\sqrt5)/2=2.61803\ldots$, due to Bundschuh (1974); for $\psi(1/x)$, $|x|\ge2$, a bound $18/7$ was
announced recently by Koizumi and Yokoi. All these numbers are values of the Tschakaloff function
$T(z)=\sum_{k\ge0}p^{k(k+1)/2}z^k$, and we use the classical explicit Pad\'e approximants of $T$, whose denominators
are Rogers--Szeg\H{o} polynomials. The new ingredient is a weighted vanishing theorem: at a primitive $e$-th root
of unity $\zeta$ and at every $\omega$ with $\omega^e=-1$, the near-diagonal Pad\'e numerators vanish to weighted
order at least $\lfloor M/e\rfloor-1$. At the theta points this forces the common factor
$\prod_{d\ \mathrm{even}\le M}\Phi_d(s)^{\lfloor M/d\rfloor}$, which saves $M^2/6+O(M)$ powers of $b$ in an
approximation of denominator about $b^{L^2+M^2}$. The same theorem explains why the method gives nothing at the
point $z=-1$, whose value is related to Minkowski's $?(e)$.
\end{abstract}

\maketitle

% ===========================================================================
\section{Introduction}\label{sec:intro}
% ===========================================================================

For a real irrational number $\xi$, the irrationality exponent $\mu(\xi)$ is the supremum of the real numbers $\mu$
for which the inequality $0<|\xi-h/k|<k^{-\mu}$ has infinitely many rational solutions $h/k$. Dirichlet's theorem
gives $\mu(\xi)\ge2$, Roth's theorem \cite{Roth1955} gives $\mu(\xi)=2$ for algebraic $\xi$, and $\mu(\xi)=2$ for
almost all $\xi$. For specific transcendental constants the upper bounds that can be proved are usually far from
$2$.

Let $\theta_3(q)=\sum_{n\in\ZZ}q^{n^2}$ and $\theta_4(q)=\sum_{n\in\ZZ}(-1)^nq^{n^2}$ be the Jacobi theta
constants, and let $\psi(r)=\sum_{n\ge0}r^{n(n+1)/2}$ be Ramanujan's theta function (so that
$\theta_2(q)=2q^{1/4}\psi(q^2)$). Our main result is the following.

\begin{theorem}\label{thm:main}
Let $\musta=(17+\sqrt{145})/12=2.42013\ldots$. For every integer $b\ge2$,
\[
\mu\bigl(\theta_3(1/b)\bigr)\le\musta,\qquad \mu\bigl(\theta_4(1/b)\bigr)\le\musta,\qquad
\mu\Bigl(\sum_{n\ge0}b^{-n^2}\Bigr)\le\musta,
\]
and for every integer $x$ with $|x|\ge2$, $\mu\bigl(\psi(1/x)\bigr)\le\musta$.
\end{theorem}

For instance, $\mu(\sum_{n\ge0}2^{-n^2})\le2.4202$ and $\mu(1.101001000100001\ldots_{(x)})\le 2.4202$, where the second
number is $\psi(1/x)$ written in base $x\ge2$. For negative $x$, the series
\[
\psi(1/x)=\sum_{n\ge0}(-1)^{n(n+1)/2}|x|^{-n(n+1)/2}
\]
has the sign pattern $+,-,-,+$ of period $4$; it is $T(1)$ at the negative nome $p=1/x$ (Lemma~\ref{lem:reductions}).

\subsection{History}
All numbers in Theorem~\ref{thm:main} are values of the series that Tschakaloff \cite{Tschakaloff1919,
Tschakaloff1921} introduced in 1919,
\[
T_q(z)=\sum_{n\ge0}z^nq^{-n(n-1)/2}\qquad(|q|>1),
\]
at rational points; see \S\ref{sec:tschakaloff}. Tschakaloff proved the irrationality of $T_q(\alpha)$ for rational
$\alpha\ne0$ and suitable rational $q$; a little earlier Bernstein and Sz\'asz \cite{BernsteinSzasz1915} had treated
$\sum q^{\nu^2}x^\nu$ with Eisenstein's continued fraction. Bundschuh \cite{Bundschuh1970} put Tschakaloff's theorem
into a general framework for entire functions, and in \cite[Satz~2]{Bundschuh1974} he gave the quantitative form:
if $q=q_1/q_2$ with $\log|q_2|=\gamma\log|q_1|$ and $0\le\gamma<2/(3+\sqrt5)$, then
\[
\mu\bigl(T_q(\alpha)\bigr)\le 1+\frac{1+\sqrt5}{2-\gamma(3+\sqrt5)}\qquad(\alpha\in\QQ^\times).
\]
For integer $q$ ($\gamma=0$) this is $\mu\le(3+\sqrt5)/2=2.618\ldots$. Zudilin \cite{Zudilin2007} gave an
elementary hypergeometric proof of the same estimate; he notes that his rational approximations are the same as those
of Tschakaloff and Bundschuh. Amou and Katsurada \cite{AmouKatsurada1999,AmouKatsurada2004} treated generalized
Tschakaloff series by other methods, and later papers, for example Amou--Katsurada--V\"a\"an\"anen
\cite[\S1.3]{AKV2001}, still quote $(3+\sqrt5)/2$ as the best exponent for $T_q$. The non-quadraticity of related
values was proved by Krattenthaler, Rochev, V\"a\"an\"anen and Zudilin \cite{KRVZ2009}. On the transcendence side,
Nesterenko's theorem \cite{Nesterenko1996} (see also \cite{DNNS1996}) shows that $\theta_3(1/b)$, $\theta_4(1/b)$ and
$\psi(1/x)$ are transcendental, but it gives no competitive irrationality exponent.

For $\psi(1/x)$, Koizumi and Yokoi \cite{KoizumiYokoi2026} recently obtained $\mu(\psi(1/x))\le18/7=2.5714\ldots$ for
every integer $x$ with $|x|\ge2$, together with bounds for two other $q$-series (the odd-divisor generating function
$\Delta$ and the $4$-regular partition function $B_4$). Their approximations come from a $q$-WZ pair, and a key
step is a common cyclotomic factor of the approximating forms (their Lemma~3.3 and \S4.7, ``Common cyclotomic
factors''). The idea of saving a cyclotomic content at a Tschakaloff point is therefore theirs. Their preprint is
not refereed, and its authors state that it was developed with AI assistance. As far as we know, no bound below
$(3+\sqrt5)/2$ was known for $\theta_3(1/b)$, $\theta_4(1/b)$ or $\sum b^{-n^2}$.

\subsection{What is new}
We use Zudilin's approximants \cite{Zudilin2007}, which are the $[n+m/n]$ Pad\'e approximants of $T_q$ and which, by
Zudilin's remark and the uniqueness of Pad\'e approximants, coincide with the approximations implicit in Bundschuh's
interpolation series (Remark~\ref{rem:padehistory}). In the explicit Pad\'e form they are
\[
Q_{L,M}(z)=\sum_{j=0}^{M}\qbin{M}{j}_p\bigl(-p^{L+1}z\bigr)^j,
\]
(a Rogers--Szeg\H{o} polynomial) and $P_{L,M}=(Q_{L,M}T)_{\le L}$, the truncation of $Q_{L,M}T$ to degree $\le L$,
where $T(z)=T_{1/p}(pz)=\sum_{k\ge0}p^{k(k+1)/2}z^k$. Our contributions are:
\begin{enumerate}
\item a \emph{weighted vanishing theorem} (Theorem~\ref{thm:content}) for these approximants: give $p-\zeta$ weight
$2$ and $w-\omega$ weight $1$, where $\zeta$ is a primitive $e$-th root of unity and $\omega^e=-1$; then
$P_{L,M}(-w)$ has weighted order at least $\lfloor M/e\rfloor-1$ at $(\zeta,\omega)$ for every $L\ge M-1$, and the
Rogers--Szeg\H{o} polynomial $H_n(w;p)$ has weighted order at least $\lfloor n/e\rfloor$;
\item as a consequence (Corollary~\ref{cor:contents}), at the theta points $z=\mp s^{a}$ ($p=s^2$, $a$ odd) the values
of $P_{L,M}$ and $Q_{L,M}$ are divisible in $\ZZ[s]$ by
\[
G_M(\pm s),\qquad G_M(s)=\prod_{\substack{d\le M\\ d\ \mathrm{even}}}\Phi_d(s)^{\lfloor M/d\rfloor},
\]
and at the points $z=p^r$ they are divisible in $\ZZ[p]$ by $\prod_{e\ \mathrm{odd}\le M/2}\Phi_e(p)^{\lfloor
M/2e\rfloor}$;
\item the resulting saving of $M^2/6+O(M)$ powers of $b$ (Lemma~\ref{lem:saving}), which turns Bundschuh's exponent
$1+\varphi$ into $1+\lambda^*$, where $\lambda^*=(5+\sqrt{145})/12$ is the positive root of $6\lambda^2-5\lambda-5$.
\end{enumerate}
The bound for $\theta_3$, $\theta_4$ and $\sum b^{-n^2}$ is, as far as we know, the first improvement on
$(3+\sqrt5)/2$ for these numbers since 1974. For $\psi(1/x)$ the bound improves Koizumi and Yokoi's $18/7$ on their
whole range $|x|\ge2$ (their Theorems~1.4 and~4.1 cover negative $x$ as well, so for negative $x$ the improvement is
in the exponent, not in coverage). The negative-$x$ case needs no complex evaluation point: it is the value at $z=1$
with the negative real nome $p=1/x$, and only the analytic estimates of \S\ref{sec:remainder} have to be stated for
$0<|p|\le\frac12$.

The vanishing theorem also explains a negative result. The point $z=-1$ of $T$ (with $p=1/4$) gives
$F=\sum_{n\ge0}(-1)^n2^{-n(n+1)}$, and Denjoy's formula \cite{Denjoy1938} for Minkowski's question mark function at
the continued fraction $e=[2;1,2,1,1,4,1,1,6,\ldots]$ gives $?(e)=12-12F$ (with the convention $?(x+1)=?(x)+1$). At
$z=-1$ the relevant points have $\omega^e=+1$ rather than $-1$, and the mechanism produces no content (only sporadic
factors of total size $O(M)$ bits are observed; Remark~\ref{rem:false}). So $\mu(?(e))\le(3+\sqrt5)/2$ is not improved here.

\subsection{Plan}
Section~\ref{sec:tschakaloff} reduces Theorem~\ref{thm:main} to values of $T$. Section~\ref{sec:pade} recalls the
explicit Pad\'e approximants and their remainder. Section~\ref{sec:content} proves the vanishing theorem and its
corollaries. Sections~\ref{sec:arith}--\ref{sec:remainder} contain the arithmetic and analytic estimates, and
Section~\ref{sec:proof} the standard lemma and the optimisation. Section~\ref{sec:remarks} gives numerical checks,
controls and open questions. The verification scripts are in the ancillary directory \path{anc/}. Everything in
the main chain is proved in the text; numerical results are labelled as such and are not used in the proofs.

\subsection*{Notation}
For $n\ge0$, $(y;q)_n=\prod_{i=0}^{n-1}(1-yq^i)$, $(y;q)_\infty=\prod_{i\ge0}(1-yq^i)$, and
\[
\qbin{n}{k}_q=\frac{(q;q)_n}{(q;q)_k(q;q)_{n-k}}\in\ZZ[q]\quad(0\le k\le n),\qquad \qbin{n}{k}_q=0\ \text{otherwise}.
\]
We use the $q$-Pascal rules \cite[Ch.~3]{Andrews1976}
\begin{equation}\label{eq:pascal}
\qbin{n}{k}_q=\qbin{n-1}{k-1}_q+q^k\qbin{n-1}{k}_q=q^{n-k}\qbin{n-1}{k-1}_q+\qbin{n-1}{k}_q
\end{equation}
and the $q$-binomial theorem \cite[Thm.~3.3]{Andrews1976}
\begin{equation}\label{eq:qbinom}
\sum_{j=0}^{n}\qbin{n}{j}_q(-1)^jq^{j(j-1)/2}y^j=(y;q)_n .
\end{equation}
$\Phi_d$ is the $d$-th cyclotomic polynomial. For $d\ge2$ it is palindromic: $s^{\varphi(d)}\Phi_d(1/s)=\Phi_d(s)$.
For $n\ge1$ we write $n'$ for the odd part of $n$. The Rogers--Szeg\H{o} polynomials \cite{Rogers1893,Szego1926},
\cite[Ch.~3, Examples]{Andrews1976} are
\[
H_n(x;q)=\sum_{k=0}^{n}\qbin{n}{k}_qx^k .
\]

% ===========================================================================
\section{The Tschakaloff function and its values at theta points}\label{sec:tschakaloff}
% ===========================================================================

For real $p$ with $0<|p|<1$ put
\[
T(z)=T_{(p)}(z)=\sum_{k\ge0}p^{k(k+1)/2}z^k=T_{1/p}(pz).
\]
(Negative $p$ is needed only for $\psi(1/x)$ with $x<0$.) This is an entire function of $z$, and it satisfies $T(z)=1+pz\,T(pz)$. Rational affine maps $\xi\mapsto r\xi+t$
($r,t\in\QQ$, $r\ne0$) preserve irrationality exponents, so Theorem~\ref{thm:main} follows from bounds for the
following values.

\begin{lemma}\label{lem:reductions}
Let $b\ge2$ be an integer, $s=1/b$, $p=s^2$. Then
\[
T(-s)=\frac b2\bigl(1-\theta_4(1/b)\bigr),\qquad T(s)=\frac b2\bigl(\theta_3(1/b)-1\bigr),\qquad
\sum_{n\ge0}b^{-n^2}=1+\frac{T(s)}{b}=\frac{1+\theta_3(1/b)}{2}.
\]
For an integer $x\ge2$, $T(1)=\psi(1/x)$ at $p=1/x$, and $T(1)=\psi(-1/x)$ at $p=-1/x$.
\end{lemma}

\begin{proof}
With $p=s^2$, $p^{k(k+1)/2}s^k=s^{k^2+2k}=s^{(k+1)^2-1}$. Hence, with $n=k+1$ and $\epsilon\in\{\pm1\}$,
\[
T(\epsilon s)=\sum_{k\ge0}\epsilon^ks^{(k+1)^2-1}=\frac{\epsilon}{s}\sum_{n\ge1}\epsilon^{n}s^{n^2},
\]
which gives $T(s)=b\sum_{n\ge1}s^{n^2}=\frac b2(\theta_3(s)-1)$ and $T(-s)=-b\sum_{n\ge1}(-1)^ns^{n^2}
=\frac b2(1-\theta_4(s))$. The remaining statements are the definitions of $\sum b^{-n^2}$ and of
$\psi(r)=\sum_{k\ge0}r^{k(k+1)/2}$, read at $r=p=\pm1/x$; no complex evaluation point is needed for $\psi(-1/x)$.
\end{proof}

(The identities were also checked numerically to $50$ digits for $b=2,3,5$, see
\path{anc/ref_wc/pade_chk.py}.)

More generally, $T(-s^{2t+1})$ and $T(s^{2t+1})$ ($t\ge0$) differ from $T(\mp s)$ by rational affine maps, so they give
nothing new. The points of interest are summarised below.

\begin{center}
\begin{tabular}{llll}
\toprule
point & $p$ & value & name \\
\midrule
$z_0=-1/b$ & $b^{-2}$ & $\frac b2(1-\theta_4(1/b))$ & $\theta_4$ point\\
$z_0=+1/b$ & $b^{-2}$ & $\frac b2(\theta_3(1/b)-1)$ & $\theta_3$ point\\
$z_0=1$ & $1/x$ & $\psi(1/x)$ & $\theta_2$ point\\
$z_0=1$ & $-1/x$ & $\psi(-1/x)$ & $\theta_2$ point, negative nome\\
$z_0=-1$ & $b^{-2}$ & $\sum_{n\ge0}(-1)^nb^{-n(n+1)}$ & false point\\
\bottomrule
\end{tabular}
\end{center}

\noindent At $b=2$ the false point is $F$, and $?(e)=12-12F$. We call it the false point because $F$ is a value of a
false theta function: the sign pattern $(-1)^n$ is not compatible with the symmetry $n\mapsto-1-n$ of
$n(n+1)$.

% ===========================================================================
\section{The explicit Pad\'e approximants}\label{sec:pade}
% ===========================================================================

Throughout, $p$ is either a real number with $0<|p|<1$ or an indeterminate; all polynomial identities below hold in
$\ZZ[p][z]$ or $\ZZ[p][[z]]$. For integers $L,M\ge0$ define
\begin{equation}\label{eq:QP}
Q_{L,M}(z)=H_M(-p^{L+1}z;p)=\sum_{j=0}^M\qbin{M}{j}_p\bigl(-p^{L+1}z\bigr)^j,\qquad P_{L,M}(z)=\bigl(Q_{L,M}(z)T(z)\bigr)_{\le L},
\end{equation}
where $(f)_{\le L}$ is the truncation of a power series to degree $\le L$, and $R_{L,M}=Q_{L,M}T-P_{L,M}$.
Explicitly,
\begin{equation}\label{eq:Pexplicit}
P_{L,M}(z)=\sum_{n=0}^{L}z^n\sum_{j=0}^{\min(n,M)}\qbin{M}{j}_p(-1)^jp^{(L+1)j+(n-j)(n-j+1)/2}.
\end{equation}
Both $P_{L,M}$ and $Q_{L,M}$ have coefficients in $\ZZ[p]$, $\deg P_{L,M}\le L$, $\deg Q_{L,M}=M$ and
$Q_{L,M}(0)=1$.

\begin{proposition}\label{prop:pade}
Let $L\ge M-1$. Then
\begin{equation}\label{eq:remainder}
R_{L,M}(z)=(-1)^M\sum_{t\ge0}p^{E_t}(p^{t+1};p)_M\,z^{L+M+1+t},
\end{equation}
where
\[
E_t=\frac{(L+M+1+t)(L+M+2+t)}{2}-\frac{M(M+1)}{2}-Mt .
\]
In particular $R_{L,M}(z)=O(z^{L+M+1})$, so $P_{L,M}/Q_{L,M}$ is the $[L/M]$ Pad\'e approximant of $T$, and the
leading coefficient of $R_{L,M}$ is $(-1)^Mp^{E_0}(p;p)_M\ne0$.
\end{proposition}

\begin{proof}
For $k\ge L+1$ the coefficient of $z^k$ in $Q_{L,M}T$ is
\[
\sum_{j=0}^{\min(k,M)}\qbin{M}{j}_p(-1)^jp^{(L+1)j}p^{(k-j)(k-j+1)/2}.
\]
Since $L\ge M-1$ we have $k\ge M$, so the
sum runs over all $0\le j\le M$. Using $(k-j)(k-j+1)/2=k(k+1)/2-kj+j(j-1)/2$ and \eqref{eq:qbinom}, the coefficient
equals
\[
p^{k(k+1)/2}\sum_{j=0}^{M}\qbin{M}{j}_p(-1)^jp^{j(j-1)/2}\bigl(p^{L+1-k}\bigr)^j=p^{k(k+1)/2}(p^{L+1-k};p)_M .
\]
Write $k=L+1+r$. The product $(p^{-r};p)_M=\prod_{i=0}^{M-1}(1-p^{i-r})$ vanishes for $0\le r\le M-1$. For
$r=M+t$, $t\ge0$,
\[
(p^{-M-t};p)_M=\prod_{m=t+1}^{t+M}(1-p^{-m})=(-1)^Mp^{-Mt-M(M+1)/2}(p^{t+1};p)_M .
\]
This gives \eqref{eq:remainder}. If $P/Q$ is a second pair with $\deg P\le L$, $\deg Q\le M$ and
$QT-P=O(z^{L+M+1})$, then $P_{L,M}Q-PQ_{L,M}$ is a polynomial of degree $\le L+M$ that is $O(z^{L+M+1})$, hence $0$;
so $P_{L,M}/Q_{L,M}$ is the Pad\'e approximant.
\end{proof}

\begin{remark}\label{rem:padehistory}
These approximants are classical. Zudilin \cite[\S2]{Zudilin2007} writes his approximations to $T_q(z)$ with two
parameters $n$ and $m$; their remainder starts at $z^{2n+m+1}$ and their denominator has degree $n$, so by the
uniqueness argument above they are the $[n+m/n]$ Pad\'e approximants, i.e.\ our $(L,M)=(n+m,n)$ after the change of
variable $T(z)=T_{1/p}(pz)$. Zudilin notes that his approximations are those of Tschakaloff \cite{Tschakaloff1919}
and Bundschuh \cite{Bundschuh1974}; he takes $m=\lfloor\varphi^{-1}n\rfloor$, i.e.\ $L/M\to\varphi=(1+\sqrt5)/2$, which is the
optimal ratio in the absence of any common factor (\S\ref{sec:proof}). The closed form \eqref{eq:QP} with a
Rogers--Szeg\H{o} denominator is just the $q$-binomial theorem.
\end{remark}

\begin{remark}\label{rem:threshold}
The hypothesis $L\ge M-1$ is needed. For $L=M-2$ the sum over $j$ in the coefficient of $z^{L+1}=z^{M-1}$ is
incomplete, and that coefficient of $Q_{L,M}T-P_{L,M}$ equals $-(-1)^Mp^{M(M-1)}\ne0$; so \eqref{eq:QP} is then not
the Pad\'e approximant. Numerically, the closed form is the Pad\'e approximant exactly when $L\ge M-1$ for all
$M\le22$ (\path{anc/base_verify.py}, item~1). All our constructions have $L\ge M$.
\end{remark}

We record two identities used later.

\begin{lemma}\label{lem:identities}
\textup{(I1)} For $L\ge M-1$, $P_{L+1,M}(z)=Q_{L,M}(pz)+pz\,P_{L,M}(pz)$.

\textup{(I2)} For $M\ge1$, $P_{M,M+1}(z)=P_{M,M}(z)-p^{2M+1}z\,P_{M-1,M}(z)$.
\end{lemma}

\begin{proof}
(I1) From $T(z)=1+pzT(pz)$ and $Q_{L+1,M}(z)=Q_{L,M}(pz)$ we get the identity
\[
Q_{L+1,M}(z)T(z)=Q_{L,M}(pz)+pz\,(Q_{L,M}T)(pz).
\]
Truncating to degree $\le L+1$ gives
$P_{L+1,M}(z)=(Q_{L,M}(pz))_{\le L+1}+pzP_{L,M}(pz)$, and the truncation does nothing because
$\deg Q_{L,M}=M\le L+1$.

(I2) Put $x=-p^Mz$. The second rule in \eqref{eq:pascal} gives
$H_{M+1}(y)=H_M(y)+p^My\,H_M(y/p)$, and with $y=px$,
$H_{M+1}(px)=H_M(px)+p^{M+1}x\,H_M(x)$, i.e.
$Q_{M,M+1}=Q_{M,M}-p^{2M+1}z\,Q_{M-1,M}$. Multiply by $T$ and truncate to degree $\le M$; since
$(zf)_{\le M}=z(f)_{\le M-1}$, this is (I2).
\end{proof}

(At $L=M-2$, (I1) fails by the term $-(-1)^Mp^{M^2}z^M$; \path{anc/ref_j23/j3.py}.)

% ===========================================================================
\section{The weighted vanishing theorem}\label{sec:content}
% ===========================================================================

\subsection{Weighted orders}
Let $y=(y_1,\dots,y_n)$ be variables with positive integer weights $\mathrm{wt}(y_i)$, and $c\in\CC^n$. For
$f\in\CC[y]$, expand $f=\sum_\alpha a_\alpha\prod_i(y_i-c_i)^{\alpha_i}$ and put
\[
v_c(f)=\min\Bigl\{\sum_i\alpha_i\,\mathrm{wt}(y_i):a_\alpha\ne0\Bigr\},\qquad v_c(0)=+\infty .
\]
This is a monomial valuation: $v_c(f+g)\ge\min(v_c(f),v_c(g))$ and $v_c(fg)=v_c(f)+v_c(g)$ (the lowest-weight parts
multiply, and the graded ring is a polynomial ring). Moreover:
\begin{enumerate}
\item[(V1)] $v_c(f)\ge1$ if and only if $f(c)=0$; if $f$ depends only on a variable $y_i$ of weight $2$ and
$f(c)=0$, then $v_c(f)\ge2$.
\item[(V2)] Let $\phi:\CC[y]\to\CC[y']$ be a ring homomorphism, $c'$ a point for the variables $y'$, and suppose
$v_{c'}(\phi(y_i-c_i))\ge\mathrm{wt}(y_i)$ for every $i$. Then $v_{c'}(\phi(f))\ge v_c(f)$ for every $f$. (Apply
$\phi$ to the expansion of $f$.)
\item[(V3)] Suppose all weights are $1$ or $2$. Let $\gamma(t)$ be a polynomial (or analytic) curve with
$\gamma(t_0)=c$. Then $\ord_{t=t_0}f(\gamma(t))\ge\lceil v_c(f)/2\rceil$. (A monomial
$\prod(y_i-c_i)^{\alpha_i}$ of weight $W$ vanishes along $\gamma$ to order $\ge\sum\alpha_i\ge W/2$.)
\end{enumerate}

We fix $e\ge1$ and a primitive $e$-th root of unity $\zeta$. We use the ring $\CC[p,x,u]$ with weights
$\mathrm{wt}(p)=2$, $\mathrm{wt}(x)=\mathrm{wt}(u)=1$, and the set of \emph{centres}
\[
\cC=\{(\zeta,x_0,u_0)\in\CC^3:\ x_0^e=-1,\ (-u_0)^e=1\}.
\]
For $k\in\ZZ$ let $\cF_k=\{f\in\CC[p,x,u]:v_c(f)\ge k\text{ for all }c\in\cC\}$. Then $\cF_k\cF_l\subset\cF_{k+l}$,
and $\cF_k=\CC[p,x,u]$ for $k\le0$.

\subsection{The operator}
Define $\CC[p]$-linear operators on $\CC[p,x,u]$ by
\[
(Xf)(p,x,u)=x\,f(p,x,u),\qquad (Sf)(p,x,u)=f(p,px,pu),\qquad J=X+S .
\]
$S$ is a ring endomorphism, and $SX=pXS$.

\begin{lemma}\label{lem:operator}
\textup{(a)} $J^n=\sum_{i=0}^n\qbin{n}{i}_pX^iS^{n-i}$; in particular $J^n1=H_n(x;p)$.

\textup{(b)} $X$, $S$ and $J$ map $\cF_k$ into $\cF_k$.

\textup{(c)} $J^e$ maps $\cF_k$ into $\cF_{k+1}$. Hence $J^m$ maps $\cF_k$ into $\cF_{k+\lfloor m/e\rfloor}$.
\end{lemma}

\begin{proof}
(a) Induction on $n$: using $SX^i=p^iX^iS$,
\[
J\sum_i\qbin{n}{i}_pX^iS^{n-i}=\sum_i\qbin{n}{i-1}_pX^iS^{n+1-i}+\sum_ip^i\qbin{n}{i}_pX^iS^{n+1-i},
\]
and the first rule in \eqref{eq:pascal} gives the claim for $n+1$. Since $S^m1=1$, $J^n1=\sum_i\qbin ni_px^i$.

(b) For $X$ this is $v_c(xf)\ge v_c(f)$. For $S$: given $c=(\zeta,x_0,u_0)\in\cC$, put
$c'=(\zeta,\zeta x_0,\zeta u_0)$; then $c'\in\cC$. The homomorphism $S$ sends
\[
p-\zeta\mapsto p-\zeta,\qquad x-\zeta x_0\mapsto px-\zeta x_0=p(x-x_0)+x_0(p-\zeta),
\]
and similarly for $u$. These images have $v_c\ge2,1,1$ respectively, so by (V2) $v_c(Sf)\ge v_{c'}(f)$. Since $c'$
runs through $\cC$, $S\cF_k\subset\cF_k$.

(c) By (a),
\[
J^e=(x^e+1)+(S^e-1)+\sum_{0<i<e}\qbin{e}{i}_pX^iS^{e-i}.
\]
Let $f\in\cF_k$ and $c=(\zeta,x_0,u_0)\in\cC$.
\begin{itemize}
\item $v_c(x^e+1)\ge1$ because $x_0^e=-1$. This is the only place where the condition on $x_0$ enters.
\item For $0<i<e$, $\qbin ei_p$ vanishes at $p=\zeta$: the numerator $(p;p)_e$ contains the factor $1-p^e$, and the
denominator $(p;p)_i(p;p)_{e-i}$ does not vanish at $\zeta$. By (V1), $v_c(\qbin ei_p)\ge2$, and
$X^iS^{e-i}f\in\cF_k$ by (b).
\item $S^e$ fixes $p$, sends $x-x_0$ to $(x-x_0)+(p^e-1)x$ and $u-u_0$ to $(u-u_0)+(p^e-1)u$. Here
$v_c((p^e-1)x)\ge2$ since $\zeta^e=1$. Expanding a monomial $(p-\zeta)^i(x-x_0)^j(u-u_0)^l$ of weight $W$, every term
of $S^e(\text{monomial})-\text{monomial}$ replaces at least one factor of weight $1$ by a factor of weight $\ge2$, so
it has weight $\ge W+1$. Hence $v_c(S^ef-f)\ge v_c(f)+1\ge k+1$.
\end{itemize}
Thus $J^ef\in\cF_{k+1}$. The second statement follows from (b) and (c).
\end{proof}

\subsection{The splitting of the numerators}
For $M\ge0$ define $\cB_M\in\ZZ[p][x,u]$ by
\begin{equation}\label{eq:Bdef}
\cB_M(x,u)=\sum_{j=0}^{M}\qbin{M}{j}_p\sum_{k=0}^{j-1}p^{k(k+1)/2}x^{j-k}u^k ,
\end{equation}
so that $\cB_0=0$ and every monomial of $\cB_M$ is divisible by $x$.

\begin{lemma}\label{lem:splitting}
Let $L\ge M-1$. With $x=-p^{L+1}z$ and $u=-p^{L+1}$,
\begin{equation}\label{eq:split}
P_{L,M}(z)=\cA_{L,M}(z)-z^{-1}\cB_M(x,u),\qquad \cA_{L,M}(z)=\sum_{n=0}^{L}p^{n(n+1)/2}(p^{L+1-n};p)_Mz^n .
\end{equation}
\end{lemma}

\begin{proof}
Fix $n\le L$. As in the proof of Proposition~\ref{prop:pade}, the full sum
\[
\sum_{j=0}^M\qbin Mj_p(-1)^jp^{(L+1)j+(n-j)(n-j+1)/2}=p^{n(n+1)/2}(p^{L+1-n};p)_M .
\]
The coefficient of $z^n$
in \eqref{eq:Pexplicit} is this full sum minus the terms with $n<j\le M$. Put $j-n=k+1$ with $k\ge0$; then
$(n-j)(n-j+1)/2=k(k+1)/2$. So
\[
\cA_{L,M}(z)-P_{L,M}(z)=\sum_{j=1}^M\qbin Mj_p(-p^{L+1})^j\sum_{k}p^{k(k+1)/2}z^{j-1-k},
\]
where the inner sum runs over $0\le k\le j-1$ with $j-1-k\le L$ (only powers $z^n$ with $n\le L$ occur in $P_{L,M}$).
Since $j-1\le M-1\le L$, the condition $j-1-k\le L$ is automatic; \emph{this is where $L\ge M-1$ is used}. Writing
$(-p^{L+1})^jz^{j-1-k}=z^{-1}x^{j-k}u^k$ gives $z^{-1}\cB_M(x,u)$.
\end{proof}

\begin{lemma}\label{lem:Brec}
For $M\ge1$, $\cB_M=J\cB_{M-1}+x\,(-pu;p)_{M-1}$. Hence
\[
\cB_M=\sum_{k=0}^{M-1}J^{M-1-k}\bigl[x\,(-pu;p)_k\bigr].
\]
\end{lemma}

\begin{proof}
Apply the first rule of \eqref{eq:pascal} to $\qbin Mj_p$ in \eqref{eq:Bdef}. The terms with $p^j\qbin{M-1}j_p$ give
$\sum_j\qbin{M-1}j_pp^j\sum_{k<j}p^{k(k+1)/2}x^{j-k}u^k=\cB_{M-1}(px,pu)=S\cB_{M-1}$, because $x^{j-k}u^k$ picks up
$p^{j}$. The terms with $\qbin{M-1}{j-1}_p$ give, after splitting off $k=j-1$,
\[
x\,\cB_{M-1}(x,u)+\sum_{i=0}^{M-1}\qbin{M-1}{i}_pp^{i(i+1)/2}xu^i=X\cB_{M-1}+x(-pu;p)_{M-1},
\]
by \eqref{eq:qbinom} with $q=p$, $y=-pu$. The closed formula follows by induction from $\cB_0=0$.
\end{proof}

(The identity \eqref{eq:split} together with Lemma~\ref{lem:Brec} was checked symbolically for $M\le6$,
$L=M-1,\dots,M+2$; \path{anc/reproof_x/identity_check.py}.)

\subsection{The theorem}

\begin{theorem}\label{thm:content}
Let $e\ge1$, let $\zeta$ be a primitive $e$-th root of unity, and let $\omega\in\CC$ with $\omega^e=-1$. On
$\CC[p,w]$ let $v=v_{(\zeta,\omega)}$ be the weighted order with $\mathrm{wt}(p)=2$, $\mathrm{wt}(w)=1$. Then:
\begin{enumerate}
\item[(H)] $v\bigl(H_n(w;p)\bigr)\ge\lfloor n/e\rfloor$ for all $n\ge0$;
\item[(X)] $v\bigl(P_{L,M}(-w)\bigr)\ge\lfloor M/e\rfloor-1$ for all $M\ge1$ and all $L\ge M-1$.
\end{enumerate}
\end{theorem}

\begin{proof}
(H) By Lemma~\ref{lem:operator}, $H_n(x;p)=J^n1\in\cF_{\lfloor n/e\rfloor}$. Apply (V2) to the substitution
$x\mapsto w$, $u\mapsto -1$ at the centre $(\zeta,\omega,-1)\in\cC$.

(X) We first bound the two parts of \eqref{eq:split}.

\emph{The part $\cA$.} For $n\le L$ we have $L+1-n\ge1$, so
$(p^{L+1-n};p)_M=\qbin{L+M-n}{M}_p(p;p)_M$. The factor $1-p^i$ vanishes at $\zeta$ iff $e\mid i$, so
$(p;p)_M$ has at least $\lfloor M/e\rfloor$ factors vanishing at $\zeta$, each of weighted order $\ge2$ by (V1).
Hence $v(\cA_{L,M}(-w))\ge2\lfloor M/e\rfloor$.

\emph{The part $\cB$.} Let $c=(\zeta,x_0,u_0)\in\cC$ and write $u_0=-\eta$ with $\eta^e=1$. The factor $1+p^iu$ of
$(-pu;p)_k=\prod_{i=1}^k(1+p^iu)$ takes the value $1-\zeta^i\eta$ at $c$, which vanishes exactly when
$i\equiv i_0\pmod e$ for the unique residue $i_0$ with $\zeta^{i_0}=\eta^{-1}$. At least $\lfloor k/e\rfloor$ of the
indices $1\le i\le k$ lie in this class, so $x(-pu;p)_k\in\cF_{\lfloor k/e\rfloor}$. By Lemmas~\ref{lem:operator}
and~\ref{lem:Brec}, the $k$-th summand of $\cB_M$ lies in $\cF_{\lfloor(M-1-k)/e\rfloor+\lfloor k/e\rfloor}$. For
integers $a,a'\ge0$ one has $\lfloor a/e\rfloor+\lfloor a'/e\rfloor\ge\lfloor(a+a'+1)/e\rfloor-1$ (write
$a=qe+r$, $a'=q'e+r'$ and note $r+r'+1\le 2e-1$). With $a+a'=M-1$ this gives
\[
\cB_M\in\cF_{\lfloor M/e\rfloor-1}.
\]

\emph{Substitution.} At $z=-w$ we have $x=p^{L+1}w$ and $u=-p^{L+1}$, and \eqref{eq:split} gives
\[
w\,P_{L,M}(-w)=w\,\cA_{L,M}(-w)+\cB_M\bigl(p^{L+1}w,\,-p^{L+1}\bigr).
\]
Take the centre $c=(\zeta,\zeta^{L+1}\omega,-\zeta^{L+1})$, which lies in $\cC$ because
$(\zeta^{L+1}\omega)^e=\omega^e=-1$. The substitution $\phi:p\mapsto p$, $x\mapsto p^{L+1}w$, $u\mapsto-p^{L+1}$ sends
\[
x-\zeta^{L+1}\omega\mapsto p^{L+1}(w-\omega)+\omega(p^{L+1}-\zeta^{L+1}),\qquad
u+\zeta^{L+1}\mapsto-(p^{L+1}-\zeta^{L+1}),
\]
which have $v\ge1$ and $v\ge2$. By (V2), $v(\phi(\cB_M))\ge\lfloor M/e\rfloor-1$. Hence
$v(wP_{L,M}(-w))\ge\min(2\lfloor M/e\rfloor,\lfloor M/e\rfloor-1)=\lfloor M/e\rfloor-1$, and since $v(w)=0$
($\omega\ne0$) and $v$ is multiplicative, (X) follows.
\end{proof}

The proof treats every $L\ge M-1$ at once and does not use (H), Lemma~\ref{lem:identities} or the uniqueness of
Pad\'e approximants. The bound (X) is sharp: \emph{numerically}, for $e\le6$, $M\le14$ and $L=M-1,\dots,M+3$, the
minimum over $\omega$ of the weighted order equals $\lfloor M/e\rfloor-1$ in every case with $M\ge e$
(\path{anc/reproof_x/minover.py}; see also \path{anc/base_jets.py} and \path{anc/ref_j23/j2.py}).

\subsection{Contents at the theta points}

\begin{corollary}\label{cor:contents}
Let $M\ge1$, $L\ge M-1$, let $a\ge1$ be odd and $r\ge0$. Put
\[
G_M(s)=\prod_{\substack{2\le d\le M\\ d\ \mathrm{even}}}\Phi_d(s)^{\lfloor M/d\rfloor},\qquad
C_M(p)=\prod_{\substack{1\le e\le M/2\\ e\ \mathrm{odd}}}\Phi_e(p)^{\lfloor M/2e\rfloor}.
\]
\begin{enumerate}
\item[(a)] \textup{($\theta_4$ points.)} With $p=s^2$: $G_M(s)$ divides $P_{L,M}(-s^a)$ in $\ZZ[s]$, and $(-s;s)_M$
divides $Q_{L,M}(-s^a)$ in $\ZZ[s]$. Moreover $G_M\mid(-s;s)_M$.
\item[(b)] \textup{($\theta_3$ points.)} With $p=s^2$: $G_M(-s)$ divides $P_{L,M}(s^a)$ and $Q_{L,M}(s^a)$ in $\ZZ[s]$.
\item[(c)] \textup{($\theta_2$ points.)} $C_M(p)$ divides $P_{L,M}(p^r)$ in $\ZZ[p]$, and
$\prod_{i\ \mathrm{odd}\le M}(1-p^i)$ divides $Q_{L,M}(p^r)$ in $\ZZ[p]$. Moreover $C_M\mid\prod_{i\
\mathrm{odd}\le M}(1-p^i)$.
\end{enumerate}
\end{corollary}

\begin{proof}
We use repeatedly: if $F\in\ZZ[s]$ vanishes to order $\ge m$ at every primitive $d$-th root of unity, then
$\Phi_d^m\mid F$ in $\ZZ[s]$. (The roots of $\Phi_d$ are simple, so $\Phi_d^m\mid F$ in $\QQ[s]$, and division by the
monic polynomial $\Phi_d^m$ stays in $\ZZ[s]$.) Distinct cyclotomic polynomials are coprime.

(a) Let $d=2e$ be even, $s_0$ a primitive $d$-th root of unity, $\zeta=s_0^2$ (a primitive $e$-th root) and
$\omega=s_0^a$. Then $\omega^e=(s_0^e)^a=(-1)^a=-1$; \emph{this is the only use of the oddness of $a$.} The curve
$s\mapsto(p,w)=(s^2,s^a)$ passes through $(\zeta,\omega)$ at $s=s_0$. By Theorem~\ref{thm:content}(X) and (V3),
\[
\ord_{s_0}P_{L,M}(-s^a)\ge\Bigl\lceil\frac{\lfloor M/e\rfloor-1}{2}\Bigr\rceil=\Bigl\lfloor\frac{\lfloor
M/e\rfloor}{2}\Bigr\rfloor=\Bigl\lfloor\frac Md\Bigr\rfloor ,
\]
using $\lceil(N-1)/2\rceil=\lfloor N/2\rfloor$ for every integer $N$. Hence $G_M\mid P_{L,M}(-s^a)$. For $Q$ we have
$Q_{L,M}(-s^a)=H_M(x;p)$ at $x=s^{2L+2+a}$, and $x_0=s_0^{2L+2+a}$ satisfies $x_0^e=(-1)^{2L+2+a}=-1$. By
Theorem~\ref{thm:content}(H) at $(\zeta,x_0)$ and (V3), $\ord_{s_0}Q_{L,M}(-s^a)\ge\lceil\lfloor M/e\rfloor/2\rceil$
for every $e\ge1$. On the other hand $(-s;s)_M=\prod_{i\le M}(1-s^{2i})/(1-s^i)$ contains $\Phi_{2e}$ exactly
$\lfloor M/e\rfloor-\lfloor M/2e\rfloor=\lceil\lfloor M/e\rfloor/2\rceil$ times and no $\Phi_d$ with $d$ odd. So
$(-s;s)_M\mid Q_{L,M}(-s^a)$, and $G_M\mid(-s;s)_M$ because $\lceil N/2\rceil\ge\lfloor N/2\rfloor$.

(b) Replace $s$ by $-s$ in (a): since $a$ is odd, $P_{L,M}(-(-s)^a)=P_{L,M}(s^a)$, and $p=s^2$ is unchanged.

(c) Let $e$ be odd, $\zeta$ a primitive $e$-th root of unity and $\omega=-\zeta^r$; then $\omega^e=(-1)^e=-1$. The
curve $p\mapsto(p,w)=(p,-p^r)$ passes through $(\zeta,\omega)$ at $p=\zeta$, and $z=p^r$ corresponds to $w=-p^r$. By
(X) and (V3), $\ord_{\zeta}P_{L,M}(p^r)\ge\lfloor\lfloor M/e\rfloor/2\rfloor=\lfloor M/2e\rfloor$, which gives
$C_M\mid P_{L,M}(p^r)$. For $Q$, $Q_{L,M}(p^r)=H_M(x;p)$ with $x=-p^{L+1+r}$, and $x_0=-\zeta^{L+1+r}$ has
$x_0^e=-1$; so $\ord_\zeta Q_{L,M}(p^r)\ge\lceil\lfloor M/e\rfloor/2\rceil$, which is the multiplicity of $\Phi_e$ in
$\prod_{i\ \mathrm{odd}\le M}(1-p^i)$ (the number of odd multiples of $e$ up to $M$). Even $e$ do not occur in that
product.
\end{proof}

\begin{remark}
(i) The divisibilities extend to odd $a<0$ and to $r<0$ in the Laurent rings $\ZZ[s,s^{-1}]$ and $\ZZ[p,p^{-1}]$,
with the same proof. (ii) Corollary~\ref{cor:contents}(c) is a statement in $\ZZ[p]$ alone, so at $p=1/x$ it applies
to every integer $x\ge2$, square or not, and equally at the negative nome $p=-1/x$. (iii) For the $\theta_2$ point $z=1$, the $Q$-side product
$\prod_{i\ \mathrm{odd}\le M}(1-p^i)$ is consistent with the classical evaluation $H_n(-1;q)=(q;q^2)_{n/2}$ for even
$n$ ($0$ for odd $n$), and at the $\theta_4$ point with $H_n(s;s^2)=(-s;s)_n$. Corollary~\ref{cor:contents}
gives the $Q$-side contents for all $L\ge M-1$, and Theorem~\ref{thm:content}(X) supplies the numerator side, which is what limits
the common factor.
\end{remark}

\begin{remark}[Why the false point gets nothing]\label{rem:false}
The only place where $\omega$ enters the proof is Lemma~\ref{lem:operator}(c): modulo higher weight,
$J^e\equiv1+x^e$. This is the operator form of the $q$-Lucas theorem \cite{Olive1965,Desarmenien1982}: at a
primitive $e$-th root of unity, $\qbin{me+i}{ke+j}_\zeta=\binom mk\qbin ij_\zeta$ for $0\le i,j<e$, hence
$H_{me+i}(x;\zeta)=(1+x^e)^mH_i(x;\zeta)$. If $x_0^e=+1$, then $1+x_0^e=2$ is a unit and nothing is gained. At the
false point $z=-1$ we have $w=1$ and the centre $x_0=\zeta^{L+1}$, so $x_0^e=+1$ for every $e$; the same holds for $z=-s^a$
with $a$ even. This is why only even $d$ occur in $G_M$, and why the false point gets no content from this
mechanism. \emph{Numerically}, with $p=s^2$, $P_{L,M}(-1)$ has no factor $\Phi_d(s)$ with $d$ even for
$M=8,12,14$, the weighted order at $\omega=s_0^a$, $a\in\{0,2\}$, is $\le1$, and $H_n(w;p)$ has weighted order $0$
along $w^e=+1$ for all $n\le22$
(\path{anc/reproof_x/verify_14.log}, \path{anc/base_verify_22.log}, item~4). For odd $M$ there are sporadic
cyclotomic factors of multiplicity one, for example $\Phi_4\Phi_{12}$ at $(L,M)=(8,7)$, $\Phi_4\Phi_{12}\Phi_{20}$ at
$(14,11)$ and $\Phi_4\Phi_{12}\Phi_{28}$ at $(20,15)$, but they amount to $O(M)$ bits in these computations (compare the
\texttt{extra\_bits} column of \path{anc/ref_wc/wc_false_b2.log}), so the normalised content at the false point is
$c=0$.
\end{remark}

\begin{remark}[A second proof, by recursion in $M$]\label{rem:recursion}
Theorem~\ref{thm:content} was first proved by a different route, which we sketch. Put $X_M(w)=P_{M-1,M}(-w)$ and
$\sigma f(p,w)=f(p,pw)$. Combining (I1) at $L=M-1$ with (I2) of Lemma~\ref{lem:identities} gives
\[
X_{M+1}=H_M(p^{M+1}w;p)-pw\,\sigma X_M+p^{2M+1}w\,X_M,\qquad X_1=1,
\]
and $q$-Pascal gives $h_{n+1}=\sigma h_n+wh_n$ for $h_n=H_n(w;p)$. One works with the lowest-weight forms at the orbit
points $P_i=(\zeta,\zeta^i\omega)$, $i\in\ZZ/e$. Since $pw-\zeta^{i+1}\omega=\zeta(w-\zeta^i\omega)+(\text{weight}\ge2)$,
$\sigma$ respects the weight filtrations and acts on lowest forms by $\lambda(U,V)\mapsto\lambda(U,\zeta V)$ while
moving $P_{i+1}$ to $P_i$. On the coefficient vector of a monomial $U^\alpha V^\beta$ over the orbit, the recursion
for $h_n$ acts by $B=\omega D+\zeta^\beta S$, where $(S\mu)_i=\mu_{i+1}$ and $(D\mu)_i=\zeta^i\mu_i$. Since
$SD=\zeta DS$, the $q$-binomial theorem gives $B^e=\omega^eI+I=0$, which proves (H). For (X), the recursion acts on
the weight-$(\lfloor M/e\rfloor-1)$ forms by $A_M=\omega D(\zeta^{2M+1}I-\zeta^{1+\beta}S)$; each $A_M$ maps the
eigenline of $S$ spanned by $v_\eta=(\eta^i)_i$ to the line of $v_{\zeta\eta}$, with factor
$\omega\zeta^{2M+1}(1-\zeta^{\beta-2M}\eta)$, and along a block $M=eN,\dots,eN+e-1$ one of these factors vanishes. Hence
the product of $e$ consecutive $A_M$ is $0$, which proves (X) for $L=M-1$; (I1) then propagates it to all $L\ge M-1$.
The identity (I2) used here needs no Pad\'e property: it is the truncation of the $q$-Pascal identity
$Q_{M,M+1}=Q_{M,M}-p^{2M+1}zQ_{M-1,M}$, as in the proof of Lemma~\ref{lem:identities}. The scripts in
\path{anc/base_verify.py}, \path{anc/ref_j1/} and \path{anc/ref_j23/} check the ingredients of this route
exactly (the $\sigma$-rule on lowest forms, $B^e=0$, the block products, (I1), (I2)).
\end{remark}

% ===========================================================================
\section{The size of the contents}\label{sec:arith}
% ===========================================================================

\begin{lemma}\label{lem:saving}
Let $b\ge2$ and $x\ge2$ be integers and $M\ge1$. Then, with absolute implied constants,
\begin{align*}
\log G_M(b)&=\tfrac{M^2}{6}\log b+O(M\log b),\\
\log|G_M(-b)|&=\tfrac{M^2}{6}\log b+O(M\log b),\\
\log C_M(x)&=\tfrac{M^2}{12}\log x+O(M\log x),\qquad C_M(x)=\prod_{e\ \mathrm{odd}\le M/2}|\Phi_e(x)|^{\lfloor M/2e\rfloor},\\
\log C^-_M(x)&=\tfrac{M^2}{12}\log x+O(M\log x),\qquad C^-_M(x)=\prod_{e\ \mathrm{odd}\le M/2}\Phi_{2e}(x)^{\lfloor M/2e\rfloor}.
\end{align*}
In particular each error term is $O(M)$ with a constant depending only on $b$, resp.\ $x$.
\end{lemma}

\begin{proof}
Since $\prod_{d\mid n}\Phi_d(y)=y^n-1$ and the odd divisors of $n$ are the divisors of $n'$,
\[
\sum_{d\ \mathrm{even}\le M}\Bigl\lfloor\frac Md\Bigr\rfloor\log|\Phi_d(y)|=\sum_{n\le M}\sum_{\substack{d\mid n\\
d\ \mathrm{even}}}\log|\Phi_d(y)|=\sum_{n\le M}\Bigl(\log|y^n-1|-\log|y^{n'}-1|\Bigr).
\]
For $y=\pm b$ and $m\ge1$, $\bigl|\log|y^m-1|-m\log b\bigr|\le\log2$. Hence both $\log G_M(b)$ and
$\log|G_M(-b)|$ equal $\log b\sum_{n\le M}(n-n')+O(M)$. Now $\sum_{n\le M}n=M^2/2+O(M)$, and grouping by the
$2$-adic valuation,
\[
\sum_{n\le M}n'=\sum_{k\ge0}\ \sum_{\substack{m\le M/2^k\\ m\ \mathrm{odd}}}m=\sum_{k:\,2^k\le
M}\Bigl(\frac{M^2}{4^{k+1}}+O\bigl(M/2^k+1\bigr)\Bigr)=\frac{M^2}{3}+O(M),
\]
because $\sum_{m\ \mathrm{odd}\le Y}m=\lceil\lfloor Y\rfloor/2\rceil^2=Y^2/4+O(Y+1)$ and the omitted tail
$\sum_{2^k>M}M^2/4^{k+1}$ is $O(1)$. So $\sum_{n\le M}(n-n')=M^2/6+O(M)$.

For $C_M$, with $N=\lfloor M/2\rfloor$, the same bookkeeping gives
\[
\begin{split}
\log C_M(x)&=\sum_{e\ \mathrm{odd}\le N}\Bigl\lfloor\frac Ne\Bigr\rfloor\log\Phi_e(x)=\sum_{n\le N}\log(x^{n'}-1)\\
&=\log x\sum_{n\le N}n'+O(N)=\frac{N^2}{3}\log x+O(M),
\end{split}
\]
using $\lfloor M/2e\rfloor=\lfloor N/e\rfloor$, $\Phi_e(x)\ge1$ for $x\ge2$, and $|\log(x^m-1)-m\log x|\le\log 2$.
For $C^-_M$, use $\prod_{e\mid m}\Phi_{2e}(x)=(x^{2m}-1)/(x^m-1)=x^m+1$ for odd $m$: then
$\log C^-_M(x)=\sum_{n\le N}\log(x^{n'}+1)=\log x\sum_{n\le N}n'+O(N)$, and the same estimate applies.
\end{proof}

\emph{Numerically}, $\log_2G_M(2)/M^2=0.1735,\ 0.1679,\ 0.1669,\ 0.16671$ for $M=80,400,2000,10^4$, and similarly for
$b=3,10$, for $G_M(-b)$, and for $C_M(x)/(M^2/2)$ (\path{anc/ref_wc/cM.py}, \path{anc/sav_formula.py}).

\begin{remark}
The saving is measured against a natural denominator of size $b^{L^2+M^2+O(M)}$ at the $\theta_3$/$\theta_4$ points
and $x^{(L^2+M^2)/2+O(M)}$ at the $\theta_2$ point (\S\ref{sec:remainder}). In both cases the content is $1/6$ of
$M^2$ in the natural unit ($\log b$, resp.\ $\tfrac12\log x$). We write $c=1/6$ for this normalised constant.
\end{remark}

% ===========================================================================
\section{Degrees, remainder and distinctness}\label{sec:remainder}
% ===========================================================================

\begin{lemma}\label{lem:degrees}
Let $L\ge M-1$, $M\ge1$.
\begin{enumerate}
\item[(a)] With $p=s^2$ and $a\ge0$, $P_{L,M}(\mp s^a)$ and $Q_{L,M}(\mp s^a)$ are polynomials in $s$ of degree at
most $D_a=L^2+M^2+(2+a)(L+M)$.
\item[(b)] $P_{L,M}(1)$ and $Q_{L,M}(1)$ are polynomials in $p$ of degree at most
$D'=\lceil(L^2+M^2)/2\rceil+L+M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \eqref{eq:Pexplicit}, the term $(n,j)$ of $P_{L,M}(\mp s^a)$ has $s$-degree at most
$f(n,j)=2j(M-j)+2(L+1)j+(n-j)(n-j+1)+an$, since $\deg\qbin Mj_p=j(M-j)$. For $n\ge j$,
$f(n+1,j)-f(n,j)=2(n-j+1)+a>0$, and $f(L,j+1)-f(L,j)=2(M-j)>0$ for $j<M$. Hence
$f(n,j)\le f(L,M)=L^2+M^2+(1+a)L+M\le D_a$. The $s$-degree of $Q_{L,M}(\mp s^a)$ is at most
$\max_j\bigl(2j(M-j)+(2L+2+a)j\bigr)=(2L+2+a)M$ (the expression increases in $j\le M$ because $L\ge M-1$), and
$(2L+2+a)M\le L^2+M^2+(2+a)(L+M)$ since $L^2+M^2\ge 2LM$ for $L\ge M$, while for $L=M-1$ one checks
$(2M+a)M\le(M-1)^2+M^2+(2+a)(2M-1)$ directly.

(b) Take half of the $s$-degrees in (a) with $a=0$: $P_{L,M}(1)$ has $p$-degree $\le(L^2+M^2+L+M)/2$, and
$Q_{L,M}(1)$ has $p$-degree $(L+1)M\le(L^2+M^2)/2+M$.
\end{proof}

In this section $p$ is real with $0<|p|\le\frac12$, we write $q=|p|$, and $|z_0|\le1$; this covers all the points of
\S\ref{sec:tschakaloff}, including the negative nome $p=-1/x$. All estimates are on absolute values, so the signs of
$p^{k(k+1)/2}$ play no role.

\begin{lemma}\label{lem:poch}
For real $p$ with $0<|p|\le\frac12$ and $q=|p|$: $e^{-2}\le(q;q)_\infty\le|(p;p)_M|\le(-q;q)_\infty\le e$ for all
$M\ge0$, and $\bigl|\qbin Mj_p\bigr|\le(-q;q)_\infty/(q;q)_\infty\le e^3$ for all $0\le j\le M$.
\end{lemma}

\begin{proof}
$-\log(q;q)_\infty=\sum_{n\ge1}-\log(1-q^n)\le\sum_n\frac{q^n}{1-q^n}\le\frac{q}{(1-q)^2}\le2$, and
$\log(-q;q)_\infty\le\sum_nq^n=\frac q{1-q}\le1$. Since $1-q^n\le|1-p^n|\le1+q^n$, the bounds for $|(p;p)_M|$ follow.
Finally $\bigl|\qbin Mj_p\bigr|=\prod_{i=1}^j\frac{|1-p^{M-j+i}|}{|1-p^i|}\le\frac{(-q;q)_\infty}{(q;q)_\infty}$.
\end{proof}

(For $0<p\le\frac12$ one has the sharper bounds $(p;p)_M\le1$ and $\qbin Mj_p\le e^2$, but we do not need them.)

\begin{lemma}[First-term dominance]\label{lem:dominance}
Let $L\ge\max(2,M-1)$, $0<|p|\le\frac12$, $q=|p|$, $0<|z_0|\le1$. Then
\[
R_{L,M}(z_0)=(-1)^Mp^{E_0}(p;p)_Mz_0^{L+M+1}(1+\eta),\qquad|\eta|\le\tfrac3{13} .
\]
In particular $R_{L,M}(z_0)\ne0$ and $\tfrac{10}{13}e^{-2}\le|R_{L,M}(z_0)|/(q^{E_0}|z_0|^{L+M+1})\le\tfrac{16}{13}e$.
\end{lemma}

\begin{proof}
By \eqref{eq:remainder}, the ratio of the absolute values of the terms $t+1$ and $t$ is
\[
q^{E_{t+1}-E_t}|z_0|\frac{|1-p^{t+M+1}|}{|1-p^{t+1}|}\le q^{L+2}\,\frac{1+q}{1-q}\le3\cdot2^{-L-2}\le\tfrac3{16},
\]
since $E_{t+1}-E_t=L+2+t$. So the terms with $t\ge1$ sum in absolute value to at most
$\frac{3/16}{1-3/16}=\frac3{13}$ times the first term, whatever their signs. The first term is nonzero because
$|1-p^i|\ge1-q^i>0$, and the bounds follow from Lemma~\ref{lem:poch}.
\end{proof}

\begin{lemma}\label{lem:Qsize}
Let $L\ge6$, $0<|p|\le\frac12$, $|z_0|\le1$. Then $|Q_{L,M}(z_0)-1|<\frac12$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:poch}, $|Q_{L,M}(z_0)-1|\le e^3\sum_{j\ge1}q^{(L+1)j}\le 2e^3q^{L+1}\le e^32^{-L}<0.32$.
\end{proof}

\begin{lemma}[Distinctness]\label{lem:distinct}
Let $0<|p|\le\frac12$, $0<|z_0|\le1$, $\xi=T(z_0)$, and let $(L,M)$ and $(L',M+1)$ satisfy $L'\ge L\ge7$, $L\ge M$.
Then
\[
0<\Bigl|\xi-\frac{P_{L',M+1}(z_0)}{Q_{L',M+1}(z_0)}\Bigr|<\Bigl|\xi-\frac{P_{L,M}(z_0)}{Q_{L,M}(z_0)}\Bigr|.
\]
In particular the two approximations are different rational numbers whenever $p,z_0\in\QQ$.
\end{lemma}

\begin{proof}
Evaluating the convergent identity $Q_{L,M}T-P_{L,M}=R_{L,M}$ at $z_0$ gives
$\delta_{L,M}:=|\xi-P_{L,M}(z_0)/Q_{L,M}(z_0)|=|R_{L,M}(z_0)|/|Q_{L,M}(z_0)|$. By Lemmas~\ref{lem:dominance}
and~\ref{lem:Qsize}, $\delta_{L,M}\in[\tfrac{20}{39}e^{-2},\tfrac{32}{13}e]\cdot q^{E_0}|z_0|^{L+M+1}$, and
$\delta_{L,M}>0$. Let
$E_0'$ be the exponent $E_0$ for $(L',M+1)$. With $K=L+M$ and $K'=L'+M+1\ge K+1$,
\[
E_0'-E_0=\frac{(K'+1)(K'+2)-(K+1)(K+2)}2-(M+1)\ge(K+2)-(M+1)=L+1 .
\]
Hence, as $|z_0|\le1$ and $L'+M+2>L+M+1$,
$\delta_{L',M+1}/\delta_{L,M}\le\frac{32\cdot39}{13\cdot20}e^3q^{L+1}=4.8\,e^3q^{L+1}\le4.8\,e^3\,2^{-8}<\frac12$.
\end{proof}

This replaces the usual determinant argument. Along $L=\lceil\lambda M\rceil$ with $1<\lambda<2$ the steps
$L'-L$ are $1$ or $2$; for steps $(L,M)\to(L+2,M+1)$ the cross-determinant $P_{L',M+1}Q_{L,M}-P_{L,M}Q_{L',M+1}$ is a
binomial $c_1z^{L+M+1}+c_2z^{L+M+2}$ rather than a monomial, and its non-vanishing at $z_0$ is not obvious. The size
argument of Lemma~\ref{lem:distinct} avoids this.

% ===========================================================================
\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}
% ===========================================================================

\begin{lemma}\label{lem:standard}
Let $\xi\in\RR$. Let $X_n$ $(n\ge n_0)$ be a strictly increasing sequence of positive reals with $X_n\to\infty$ and
$X_{n+1}/X_n\to1$, and let $\alpha,\beta>0$. Suppose that there are integers $A_n,B_n$, $B_n\ne0$, such that
\begin{enumerate}
\item[(i)] $\log|B_n|\le(\alpha+o(1))X_n$;
\item[(ii)] $0<|B_n\xi-A_n|\le e^{-(\beta+o(1))X_n}$;
\item[(iii)] $A_n/B_n\ne A_{n+1}/B_{n+1}$ for all $n\ge n_0$.
\end{enumerate}
Then $\xi$ is irrational and $\mu(\xi)\le1+\alpha/\beta$.
\end{lemma}

\begin{proof}
Let $0<\varepsilon<\beta/2$. There is $n_1\ge n_0$ such that for $n\ge n_1$: $|B_n|\le e^{(\alpha+\varepsilon)X_n}$,
$|B_n\xi-A_n|\le e^{-(\beta-\varepsilon)X_n}$ and $X_{n+1}\le(1+\varepsilon)X_{n-1}$. Let $h/k$ be a rational
number with $k\ge1$ so large that $e^{-(\beta-\varepsilon)X_{n_1}}\ge1/(2k)$. Let $n>n_1$ be minimal with
$e^{-(\beta-\varepsilon)X_n}<1/(2k)$. Then $(\beta-\varepsilon)X_{n-1}\le\log(2k)$, and, since $X$ is increasing,
$|B_m\xi-A_m|<1/(2k)$ for $m\in\{n,n+1\}$. By (iii) one of these $m$ has $A_m/B_m\ne h/k$, so
\[
1\le|A_mk-hB_m|=\bigl|k(A_m-B_m\xi)+B_m(k\xi-h)\bigr|<\tfrac12+|B_m||k\xi-h|,
\]
that is, $|k\xi-h|>1/(2|B_m|)\ge\frac12e^{-(\alpha+\varepsilon)X_{n+1}}$. Since
$X_{n+1}\le(1+\varepsilon)X_{n-1}\le(1+\varepsilon)\log(2k)/(\beta-\varepsilon)$,
\[
\Bigl|\xi-\frac hk\Bigr|>\frac1{2k}(2k)^{-(\alpha+\varepsilon)(1+\varepsilon)/(\beta-\varepsilon)} .
\]
In particular $\xi\ne h/k$ for every $h/k$ with $k$ large, so $\xi$ is irrational; and letting $\varepsilon\to0$ gives
$\mu(\xi)\le1+\alpha/\beta$.
\end{proof}

\begin{proposition}\label{prop:general}
Let $\xi$ be one of the following, and define $\ell$, $N_{L,M}$ and $g_M$ accordingly:
\begin{center}
\begin{tabular}{lllll}
\toprule
$\xi$ & $(p,z_0)$ & $\ell$ & $N_{L,M}$ & $g_M$ \\
\midrule
$T(-1/b)$ & $(b^{-2},-b^{-1})$ & $\log b$ & $b^{D_1}$ & $G_M(b)$\\
$T(1/b)$ & $(b^{-2},b^{-1})$ & $\log b$ & $b^{D_1}$ & $|G_M(-b)|$\\
$T(1)$ & $(x^{-1},1)$ & $\frac12\log x$ & $x^{D'}$ & $C_M(x)$\\
$T(1)$ & $(-x^{-1},1)$ & $\frac12\log x$ & $x^{D'}$ & $C^-_M(x)$\\
\bottomrule
\end{tabular}
\end{center}
with $b,x\ge2$ integers, $D_1$, $D'$ as in Lemma~\ref{lem:degrees} and $C_M$, $C^-_M$ as in Lemma~\ref{lem:saving}.
Let $L\ge M\ge1$. Then $A=N_{L,M}P_{L,M}(z_0)/g_M$ and $B=N_{L,M}Q_{L,M}(z_0)/g_M$ are integers, and if $L\ge6$,
\begin{align*}
\log|B|&\le\bigl(L^2+M^2-\tfrac16M^2\bigr)\ell+O(L+M),\\
\log|B\xi-A|&=-\bigl(2LM-M^2+\tfrac16M^2\bigr)\ell+O(L+M),
\end{align*}
with $B\ne0$, $B\xi-A\ne0$ and implied constants depending only on $b$ or $x$.
\end{proposition}

\begin{proof}
\emph{Integrality.} Consider the $\theta_4$ point. By Lemma~\ref{lem:degrees}(a), $\Pi(s):=P_{L,M}(-s)$ (with $p=s^2$) is
in $\ZZ[s]$ of degree $\le D_1$, and by Corollary~\ref{cor:contents}(a), $\Pi=G_M\cdot\Pi_1$ with $\Pi_1\in\ZZ[s]$,
$\deg\Pi_1\le D_1-\deg G_M$. So
\[
b^{D_1}P_{L,M}(z_0)=\bigl(b^{\deg G_M}G_M(1/b)\bigr)\bigl(b^{D_1-\deg G_M}\Pi_1(1/b)\bigr)=G_M(b)\cdot(\text{integer}),
\]
because $G_M$ is a product of palindromic polynomials. The same argument applies to $Q_{L,M}$ (whose content
$(-s;s)_M$ is divisible by $G_M$). At the $\theta_3$ point the content is $G_M(-s)$, whose reciprocal polynomial is
$\pm G_M(-s)$, so $b^{\deg G_M}G_M(-1/b)=\pm G_M(-b)$. At the $\theta_2$ point use Lemma~\ref{lem:degrees}(b),
Corollary~\ref{cor:contents}(c) and $x^{\varphi(e)}\Phi_e(1/x)=\pm\Phi_e(x)$ (also for $e=1$). At the negative nome
$p=-1/x$ the same two results apply (they are statements in $\ZZ[p]$, and the degree bound does not depend on the
sign of $p$), now with $x^{\varphi(e)}\Phi_e(-1/x)=\pm\Phi_e(-x)$ (for $e\ge3$ by palindromy, for $e=1$ directly) and
$|\Phi_e(-x)|=\Phi_{2e}(x)$ for odd $e$ (for $e=1$: $|\Phi_1(-x)|=x+1=\Phi_2(x)$).

\emph{Sizes.} In all four cases $\log N_{L,M}=(L^2+M^2)\ell+O(L+M)$, $\log g_M=\frac16M^2\ell+O(M)$ by
Lemma~\ref{lem:saving}, $\frac12\le|Q_{L,M}(z_0)|\le\frac32$ by Lemma~\ref{lem:Qsize}, and by
Lemma~\ref{lem:dominance}
\[
\log|R_{L,M}(z_0)|=E_0\log|p|+(L+M+1)\log|z_0|+O(1)=-(L^2+2LM)\ell+O(L+M),
\]
because $E_0=\frac12(L^2+2LM)+O(L+M)$ and $\log|p|=-2\ell$. Finally $B\xi-A=N_{L,M}R_{L,M}(z_0)/g_M$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:reductions} it suffices to treat $\xi=T(\mp1/b)$ with $p=b^{-2}$ and $\xi=T(1)$ with $p=\pm1/x$. Fix
$\lambda\in(1,2)$ and, for $M\ge6$, put $L=L(M)=\lceil\lambda M\rceil$; then $L\ge M+1\ge7$. Let $A_M,B_M$ be the integers of Proposition~\ref{prop:general} and $X_M=M^2$. Since
$L=\lambda M+O(1)$,
\[
\log|B_M|\le\bigl(\lambda^2+1-c\bigr)M^2\ell+O(M),\qquad \log|B_M\xi-A_M|=-\bigl(2\lambda-1+c\bigr)M^2\ell+O(M),
\]
with $c=\frac16$. Condition (iii) of Lemma~\ref{lem:standard} holds by Lemma~\ref{lem:distinct}, since
$L(M+1)\ge L(M)$. Hence $\xi$ is irrational and
\begin{equation}\label{eq:mulambda}
\mu(\xi)\le1+f(\lambda),\qquad f(\lambda)=\frac{\lambda^2+1-c}{2\lambda-1+c}=\frac1{\tau(\lambda)},\quad
\tau(\lambda)=\frac{2\lambda-1+c}{\lambda^2+1-c}.
\end{equation}
The derivative of $f$ vanishes when $2\lambda(2\lambda-1+c)=2(\lambda^2+1-c)$, i.e.
\begin{equation}\label{eq:lambdastar}
\lambda^2-(1-c)\lambda-(1-c)=0 .
\end{equation}
At the positive root $\lambda^*$ we have $\lambda^{*2}+1-c=(1-c)(\lambda^*+2)$ and
$\lambda^*(2\lambda^*-1+c)=2(1-c)(\lambda^*+1)-(1-c)\lambda^*=(1-c)(\lambda^*+2)$, so $f(\lambda^*)=\lambda^*$. For
$c=\frac16$, \eqref{eq:lambdastar} reads $6\lambda^2-5\lambda-5=0$, so $\lambda^*=(5+\sqrt{145})/12=1.42013\ldots\in(1,2)$
and
\[
\mu(\xi)\le1+\lambda^*=\frac{17+\sqrt{145}}{12}.
\]
By Lemma~\ref{lem:reductions} and the invariance of $\mu$ under rational affine maps, this proves the theorem.
\end{proof}

\begin{remark}[Control: no content]\label{rem:control}
With $g_M=1$ (i.e.\ $c=0$), \eqref{eq:lambdastar} becomes $\lambda^2-\lambda-1=0$, so $\lambda^*=\varphi$ and the
bound is $1+\varphi=(3+\sqrt5)/2$: exactly Bundschuh's exponent for integer $q$, and the optimal ratio $L/M\to\varphi$
of Remark~\ref{rem:padehistory}. This is what the argument gives at the false point $z_0=-1$, where
Corollary~\ref{cor:contents} supplies nothing.
\end{remark}

\begin{remark}[Rational nomes; a sketch]\label{rem:rational}
Let $p=\pm u/v$ with coprime integers $1\le u<v$, and put $\gamma=\log u/\log v$. Running the same bookkeeping for
$\xi=\psi(\pm u/v)=T(1)$, with natural unit $\ell=\frac12\log v$, denominator $v^{D'}$, the homogenised cyclotomic
content, and the remainder of size $(u/v)^{E_0}$, gives $\mu(\xi)\le1+f(\lambda)$ with
\[
f(\lambda)=\frac{\lambda^2+1-c}{2\lambda-1+c-\gamma\lambda(\lambda+2)},\qquad c=\tfrac16 .
\]
A short computation gives $f'(\lambda)\propto(1-\gamma)\bigl(\lambda^2-(1-c)\lambda-(1-c)\bigr)$, so the optimal
$\lambda$ is the same $\lambda^*$ for every $\gamma$, and $f(\lambda^*)=\lambda^*/(1-\gamma(1+\lambda^*))$. This
suggests
\[
\mu\bigl(\psi(\pm u/v)\bigr)\le1+\frac{\lambda^*}{1-\gamma(1+\lambda^*)}\qquad\text{for }\gamma<\frac1{1+\lambda^*}=0.4132\ldots,
\]
which is Bundschuh's $1+\varphi/(1-\gamma(1+\varphi))$ with $\varphi$ replaced by $\lambda^*$; the admissible range of
$\gamma$ grows from $1/(1+\varphi)=0.382$ to $0.413$. (In this range $|p|\le\frac12$ automatically, so the estimates of
\S\ref{sec:remainder} apply.) We have not written out the details (in particular the lower bound for the homogenised
cyclotomic values), so this is a sketch, not a theorem. \emph{Numerically} the whole chain at $p=-2/9$ and $p=2/25$
($M=30,\dots,60$) gives fitted $\tau_\infty=0.180$ and $0.353$ against the predicted $0.167$ and $0.337$
(\path{anc/psi_neg/gamma_curve.log}, \path{anc/psi_neg/analyse.log}).
\end{remark}

% ===========================================================================
\section{Remarks, numerical checks and questions}\label{sec:remarks}
% ===========================================================================

\subsection{Numerical confirmation}
The following measurements are \emph{numerical}; they are not used in the proofs. For $\lambda=1.42$ and
$M=40,\dots,80$ the script \path{anc/ref_wc/wc_check.py} computes integers $A_M,B_M$ as in
Proposition~\ref{prop:general}, but with $L=\mathrm{round}(\lambda M)$ instead of $\lceil\lambda M\rceil$ and with the
actual degree $D=\max(\deg P,\deg Q)$ instead of $D_1$, $D'$; it divides only by the proved content $g_M$. It computes
$\xi$ by exact truncated sums with a rigorous tail bound, and
\[
\tau_G(M)=\frac{-\log|B_M\xi-A_M|}{\log|B_M|},\qquad \mu_M=1+\frac{\log|B_{M+1}|}{-\log|B_M\xi-A_M|}.
\]
For every row it also confirms $g_M\mid A_M,B_M$, the sign and size of $R_{L,M}(z_0)$ predicted by
Lemma~\ref{lem:dominance} (relative deviation from the first term $\le4\cdot10^{-12}$) and $Q_{L,M}(z_0)=1.000000$ to
six digits. The rows at the negative nome $p=-1/x$ come from the independent script \path{anc/psi_neg/psi_wc.py}
(same $\lambda$, same range of $M$, same checks).

\begin{center}
\begin{tabular}{lcccc}
\toprule
point & $\tau_G(80)$ & fitted $\tau_\infty$ & $\mu_{78},\ \mu_{79}$ & prediction $\tau$, $\mu$\\
\midrule
$\theta_4$, $b=2$ & $0.7176$ & $0.7114$ & $2.4272,\ 2.4441$ & $0.7042$, $2.4201$\\
$\theta_3$, $b=2$ & $0.7165$ & $0.7107$ & $2.4294,\ 2.4462$ & $0.7042$, $2.4201$\\
$\psi(1/2)$ & $0.7129$ & $0.6982$ & $2.4245,\ 2.4465$ & $0.7042$, $2.4201$\\
$\psi(1/3)$ & $0.7136$ & $0.6988$ & $2.4230,\ 2.4450$ & $0.7042$, $2.4201$\\
$\psi(-1/2)$ & $0.7148$ & $0.6997$ & $2.4206,\ 2.4426$ & $0.7042$, $2.4201$\\
$\psi(-1/3)$ & $0.7143$ & $0.6995$ & $2.4216,\ 2.4436$ & $0.7042$, $2.4201$\\
false point, $b=2$, $\lambda=1.618$ & $0.6271$ & $0.6180$ & $2.6421,\ 2.6235$ & $0.6180$, $2.6180$\\
false point, $p=-\frac12$, $\lambda=1.618$ & $0.6271$ & $0.6180$ & $2.6422,\ 2.6237$ & $0.6180$, $2.6180$\\
\bottomrule
\end{tabular}
\end{center}

The fits use $1,1/M,1/M^2$ and straddle the prediction. The residual drift comes from the lower-order terms in
Lemma~\ref{lem:saving}, which fluctuate with $M$ and have either sign at this range: $\log g_M/(M^2\ell)$ at $M=80$ is
$0.1735$ at the $\theta_4$ point ($b=2$) but $0.1653$ for $\psi(1/2)$, on either side of $1/6$. A fit in powers of $1/M$
does not capture such terms. The asymptotic value is a consequence of the exact bookkeeping of
Proposition~\ref{prop:general}, not of the fit. The
consecutive exponents $\mu_M$ alternate because $L(M+1)-L(M)$ alternates between $1$ and $2$. Logs:
\path{anc/ref_wc/*.log}; earlier independent runs: \path{anc/tau_theta4.log}, \path{anc/tau_theta3.log},
\path{anc/tau_theta2.log}, \path{anc/tau_false.log}.

The actual greatest common divisor of $A_M$ and $B_M$ (before dividing by $g_M$) is sometimes larger than the proved
content. \emph{Numerically}, for $M\le64$ and $\lambda\in\{1,1.42,1.618\}$ the polynomial gcd of $P_{L,M}(z_0)$ and
$Q_{L,M}(z_0)$ always contains $G_M$ (or $G_M(-s)$), and the extra factors are sporadic, of multiplicity one, at
indices $d$ with $\frac d2\mid 2L+3$; they contribute $O(M)$ bits on average (for example $88$ extra bits at
$M=80$, $\theta_4$, $b=2$). At $M\le30$ the gcd equals $G_M$ exactly whenever no extra factor occurs.

\subsection{Controls}
Following the practice of testing an argument on cases where the conclusion is known to fail:
\begin{enumerate}
\item \emph{No content.} Setting $c=0$ returns Bundschuh's $(3+\sqrt5)/2$ exactly (Remark~\ref{rem:control}), and the
false point, where the proved content is $1$, measures $\tau_\infty=0.6180$ (table above).
\item \emph{The false point.} Theorem~\ref{thm:content} fails at $\omega^e=+1$ at the named step
(Lemma~\ref{lem:operator}(c): $1+x_0^e=2$). The computed cyclotomic content at $z=-1$ consists only of sporadic
factors of multiplicity one, $O(M)$ bits, so $c=0$ there (Remark~\ref{rem:false}).
\item \emph{The $-1$ in Theorem~\ref{thm:content}\textup{(X)} is load-bearing.} Without it, the count in the proof of
Corollary~\ref{cor:contents}(a) would give $P$ the $Q$-side multiplicity $\lceil\lfloor M/e\rfloor/2\rceil$, i.e.\ the
content $(-s;s)_M$ of size about $b^{M^2/2}$, hence $c=\frac12$ and $\mu\le2$; compare item~(5). Numerically the minimum over $L$ and $a$ of the multiplicity of $\Phi_d$ in $P_{L,M}(-s^a)$ is
exactly $\lfloor M/d\rfloor$, so Corollary~\ref{cor:contents}(a) is sharp (for $M\le14$).
\item \emph{Below the threshold.} At $L=M-2$ the closed form is not the Pad\'e approximant, (I1) fails by an explicit
term, and $G_M$ divides $P_{M-2,M}(-s)$ for no $M\le22$ (\path{anc/base_verify_22.log}).
\item \emph{$c>\frac12$ is impossible.} If a construction of this shape had $c>\frac12$, then at $\lambda=1$ we would
get $\tau=(1+c)/(2-c)>1$, i.e.\ distinct approximations with $|B_n\xi-A_n|\le|B_n|^{-\tau+o(1)}$, $\tau>1$, and
$\log|B_{n+1}|\sim\log|B_n|$. Then $1\le|A_nB_{n+1}-A_{n+1}B_n|\le|B_{n+1}||B_n\xi-A_n|+|B_n||B_{n+1}\xi-A_{n+1}|\to0$, a
contradiction. So $c\le\frac12$ is forced by the bookkeeping alone, whatever $\xi$ is, and $c=\frac12$ would give
$\mu\le2$. The value $c=\frac16$ is well inside this range. (The trivial cap, all of $(s^2;s^2)_M$, would have
even-index part $\frac23M^2$, which is far above $\frac12$; so the cap does not explain $\frac16$.)
\item \emph{Weights.} With weights $(1,1)$ instead of $(2,1)$ the $\sigma$-rule of Remark~\ref{rem:recursion} fails in
$73$ of $100$ test cases, and with the factor $\zeta^\beta$ omitted in $69$ of $80$
(\path{anc/ref_j1/j1_control.log}).
\item \emph{False point at the negative nome.} At $z=-1$, $p=-1/x$ (value $\sum_k\pm x^{-k(k+1)/2}$ with sign
pattern $+,+,-,-$) the relevant $\omega$ is again $1$, with $\omega^e=+1$, so the argument fails at the same named
step. \emph{Numerically}, $P_{L,M}(-1)$ has only sporadic factors $\Phi_2$, $\Phi_6$, $\Phi_{10}$ of multiplicity one
at odd $M$ and none at even $M$ ($M\le14$), and the whole chain gives $\tau_\infty=0.6180$, Bundschuh's value (table
above; \path{anc/psi_neg/content_check_14.log}).
\item \emph{The two-value route gives less.} One can also write $\psi(-1/x)=\mathrm{Re}\bigl[(1+i)T(i)\bigr]$ at the
positive nome $p'=1/x$ (since $(1+i)i^k$ has real part $(-1)^{k(k+1)/2}$). Here $\omega=-i$, and $\omega^e=-1$
only for $e\equiv2\pmod4$. \emph{Numerically} ($M\le14$) the common cyclotomic content of the real and imaginary
parts of $P_{L,M}(i)$ is exactly $\prod_{d\equiv2\ (4)}\Phi_d(p')^{\lfloor M/2d\rfloor}$, as
Theorem~\ref{thm:content}(X) predicts. This is about a quarter of the direct content $C^-_M$; it contains $C^-_M$ in
none of the $65$ cases tested, and the denominator becomes $|Q_{L,M}(i)|^2$. So the direct route at the negative
real nome is the right one.
\end{enumerate}

\subsection{The false point and Minkowski's ?(e)}
The value $?(e)=12-12F$, $F=T(-1)$ at $p=1/4$, is the case that motivated this work. Bundschuh's theorem gives
$\mu(?(e))\le(3+\sqrt5)/2$, and Theorem~\ref{thm:content} explains why the cyclotomic mechanism does not improve it:
the Pad\'e table of $T$ carries no systematic cyclotomic content at $z=-1$ (only sporadic factors, $O(M)$ bits). One can try to import content from a theta partner.
We tested one type~II Hermite--Pad\'e system for $(T(z),T(sz))$ with a common denominator of degree $2n$, evaluated at
$z=-1$, which pairs $F$ with the $\theta_4$ value. \emph{Numerically}, the linear form in $F$ does acquire odd
cyclotomic content (about $106$ bits at $n=14$), but the doubled denominator degree costs more: the measured
$\tau_F$ is $0.31$, $0.36$, $0.34$, $0.27$ at $L/n=2,3,4,6$ ($n=14$), and a heuristic asymptotic count gives at best
about $0.44$, far below the $0.618$ of the plain Pad\'e approximants. So this pairing does not help.

\subsection{Questions}
\begin{enumerate}
\item Can the false point be improved, i.e.\ is $\mu(?(e))<(3+\sqrt5)/2$? Our analysis shows that a different
source of common factors is needed.
\item The $Q$-side content $\Phi_{2e}^{\lceil\lfloor M/e\rfloor/2\rceil}$ is larger than the $P$-side content
$\Phi_{2e}^{\lfloor M/2e\rfloor}$ whenever $\lfloor M/e\rfloor$ is odd. Is there a modification of the approximants
(for example a combination of neighbouring Pad\'e approximants) whose numerators inherit the larger content? A
normalised content $c$ would give $\mu\le1+\lambda^*(c)$ with \eqref{eq:lambdastar}.
\item The sporadic extra factors at $d$ with $\frac d2\mid 2L+3$ suggest a finer structure. Can they be made
systematic by choosing $L$ along arithmetic progressions?
\item Bundschuh's theorem covers rational $q=q_1/q_2$ and imaginary quadratic fields. The contents are polynomial
identities, so they persist in those settings; the bookkeeping changes because the denominator $q_2$ enters.
Remark~\ref{rem:rational} sketches the rational case for $\psi$; the $\theta_3$/$\theta_4$ points at rational $s$ and
the imaginary quadratic case have not been worked out.
\item Koizumi and Yokoi combine cyclotomic content with $q$-WZ approximants. Is there a common framework in which
both their approximations and the Pad\'e approximants here appear, and which yields further savings?
\end{enumerate}

\subsection*{Ancillary files}
The directory \path{anc/} contains the verification scripts and their logs (Python~3 with \texttt{python-flint},
\texttt{gmpy2}, \texttt{sympy}, \texttt{mpmath}, \texttt{numpy}); run each script from its own directory.
\path{reproof_x/} checks Lemmas~\ref{lem:splitting}--\ref{lem:Brec} and Theorem~\ref{thm:content} with exact jets;
\texttt{ref\_j1/} and \texttt{ref\_j23/} check the recursion route of Remark~\ref{rem:recursion} and the identities
(I1), (I2) (\texttt{ref\_j1} scripts take the path \texttt{..} as first argument);
\path{base_verify.py} (which imports \path{cyclo_sav.py}, \path{base_ideal.py}, \path{base_jets.py},
\path{pcontent.py}) checks Proposition~\ref{prop:pade}, Corollary~\ref{cor:contents} and the controls;
\texttt{ref\_wc/} contains the whole-chain measurements of \S\ref{sec:remarks};
\path{sav_formula.py} and \path{tau_saved.py} compute the saving and the exponents;
\texttt{psi\_neg/} treats the negative nome: \path{content_check.py} (contents and controls~(7), (8)),
\path{psi_wc.py} (whole chain at $p=\pm u/v$, arguments $a\ b\ z_0\ \lambda\ M_0\ M_1$ for $p=a/b$),
\path{analyse.py}, \path{xcheck.py} (remainder and $Q$ sizes) and \path{gamma_curve.py} (Remark~\ref{rem:rational}).

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The
author directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}